\documentclass{article}
\usepackage{mlmodern}
\usepackage[fontsize=11pt]{fontsize}
\usepackage{amsmath,amssymb,amsthm,amsfonts}
\usepackage[margin=1.5in]{geometry}

\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=RoyalBlue,citecolor=RoyalBlue,urlcolor=RoyalBlue]{hyperref}

\usepackage{titlesec}
\titleformat{\section}{\centering\normalfont\normalsize}{\thesection.}{5pt}{\bfseries}

\titleformat{\subsection}[runin]
  {\normalfont\normalsize}
  {\thesubsection.}{.5em}{\bfseries}[.]
\titlespacing*{\subsection}
  {0pt}{.5\baselineskip plus .7\baselineskip}{.5em}

\allowdisplaybreaks[1]

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\tt doi:\nolinkurl{#1}}}
\newcommand{\arXiv}[1]{\href{https://arxiv.org/abs/#1}{\tt arXiv:#1}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\DeclareMathOperator{\covol}{covol}

\usepackage{tikz}
\newcommand{\UpperHalf}{\mathbb H}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\RealPart}{\operatorname{Re}}
\newcommand{\ImagPart}{\operatorname{Im}}

\title{\bfseries\Large An elementary proof of the  sphere packing theorems in 8 and 24 dimensions}
\author{\normalsize Lark Song}
\date{}

\begin{document}

\maketitle

\begin{abstract}
We prove the sphere packing theorems in $\R^8$ and $\R^{24}$ by combining a theta function identity of Odlyzko and Sloane with the maximum principle.
\end{abstract}

\section*{Acknowledgments}

\subsection*{Human interactions}
The author thanks Henry Cohn for raising the question of whether our method might yield a simpler proof of a related result, which led to several simplifications of the proof.
The author is grateful to Alexei Poltoratski for teaching complex analysis basics and to Thomas Hales, Emanuel Milman, Matteo Novaga for the conversations that shaped a broader unifying project, which began with optimal partition of space and unexpectedly inspired this work.

\subsection*{Machine interactions}
The proofs are largely due to GPT 6.3 Astra. The author's job was relegated to presenting the arguments in an understandable manner.

\section{Why 8 and 24?}

For a periodic packing in Euclidean space $\R^d$, the theta series about a center $x_0$ records the distances from $x_0$ to all the centers.
At $z=\ii t$, each center at squared distance $\delta$ contributes $\ee^{-\pi t\delta}$, where $t>0$.
The contribution of $x_0$ itself is $1$.
For large $t$ almost all the rest comes from its nearest neighbors.
As $t$ decreases to zero, centers farther and farther away begin to matter.
The theta series multiplied by $t^{d/2}$ then tends to the number of centers per unit volume.

\begin{theorem}\label{thm:packing}
The maximum packing density of congruent balls is $\pi^4/384$ in $\R^8$ and $\pi^{12}/12!$ in $\R^{24}$.
Up to isometry and scaling, the unique periodic maximizers are $E_8$ and the Leech lattice, respectively.
\end{theorem}

Cohn and Elkies showed how a single radial function, judiciously chosen, can bound the density of every sphere packing in a given dimension. The function must be nonpositive at and beyond the minimum distance and its Fourier transform nonnegative everywhere. Their linear programming bound came tantalizingly close to the densities of $E_8$ and the Leech lattice, within factors of $1.000001$ and $1.0007071$, respectively. They conjectured that the bound could be made sharp in both dimensions. A great deal of beautiful mathematics lay hidden in those last few decimal places. In a remarkable application of modular forms, Viazovska found the elusive ``magic function'' in dimension $8$. Building on her breakthrough, Cohn, Kumar, Miller, Radchenko and Viazovska found its counterpart in dimension $24$. Their functions also give uniqueness among periodic packings.

We hope to share some of the beauty of these theorems with readers who have never seen a modular form. Our route goes through theta series and the maximum principle, without requiring us to construct the magic functions.

We owe much of the proof that follows to Odlyzko, Sloane, Cohn and Elkies.
When Odlyzko and Sloane proved their theta function identity, they expressed the hope that it would give better upper bounds for packing densities \cite{OdlyzkoSloane1980}.
In dimensions $8$ and $24$ their identity, with the help of some elementary analysis, takes us all the way to the sharp bounds.

For $z$ in the upper half-plane $\UpperHalf$ let $Sz=-1/z$.
We write $q_z=\ee^{\pi\ii z}$ and $q_z^\sigma=\ee^{\pi\ii z\sigma}$ for real $\sigma$.
A center at squared distance $\delta$ contributes $q_z^\delta$ to the theta series at $z$.
At $z=\ii t$ we recover $\ee^{-\pi t\delta}$.

Let $A$ be the average of the theta series about the centers in one period.
The coefficient of $q_z^\delta$ in $A$ is the average number of centers at squared distance $\delta$ and hence is nonnegative.
In dimensions $8$ and $24$ the transform of $A$ under $S$ is
\[
 B(z)=z^{-d/2}A(Sz).
\]
By the identity of Odlyzko and Sloane, $B$ also has nonnegative coefficients.
Cohn used this positivity on both sides to prove the linear programming bound by taking derivatives along the imaginary axis \cite{Cohn2002}.

We move one unit to the right.
In either series the move from $\ii t$ to $1+\ii t$ changes only the arguments of the terms, so the real part of the sum can only go down.
If there were a denser packing, the two arrows in Section \ref{sec:maximum} would force a nonconstant harmonic function to take its maximum at an interior point.

Let $\Lambda$ denote either $E_8$ or the Leech lattice, scaled so that a fundamental cell has volume one.
Both are even unimodular lattices \cite{ConwaySloane1999}.
In other words, all squared lengths are even integers and $\Lambda$ equals its dual $\Lambda^*$.
The dual consists of all vectors whose inner products with the vectors of $\Lambda$ are integers.

For a lattice the theta series is the same about every lattice point, so averaging changes nothing.
We write $E$ for the theta series of $\Lambda$.
Moving one unit to the right multiplies each term by $\ee^{\pi\ii\delta}$.
Since $\delta$ is even, we lose nothing at all.
Poisson summation identifies the transform of $E$ under $S$ with the theta series of $\Lambda^*$, so we get back $E$.

Let $d=8r$ be the dimension of $\Lambda$ and $m$ the squared length of a shortest nonzero vector of $\Lambda$.
We call the vectors of squared length $m$ the minimal vectors of $\Lambda$.
For $E_8$ we have $r=1$ and $m=2$.
For the Leech lattice we have $r=3$ and $m=4$.
In both cases
\[
 m=r+1.
\]

We compare $\Lambda$ with a periodic packing whose centers are at least $\sqrt m$ apart.
For the moment suppose there is one center per unit volume, so that $A$ and $B$ both have constant term one by \eqref{eq:poisson} below.
In $A-E$ the constant terms cancel and the first possible power left is $q_z^m$.
Its coefficient is the difference between the average number of neighbors at distance $\sqrt m$ and the number of minimal vectors of $\Lambda$.
If the centers are all farther apart, this coefficient is negative.

For the maximum principle we want a function bounded at both ends of the imaginary axis.
Dividing $A-E$ by a function with leading term proportional to $q_z^m$ gives a finite limit at infinity and retains the coefficient of $q_z^m$ up to a constant factor.
As $z$ tends to infinity up the imaginary axis, $Sz$ tends to zero.
Since $A(Sz)-E(Sz)=z^{d/2}(B(z)-E(z))$, we want the denominator to supply the same factor $z^{d/2}$.

Two of the Jacobi theta functions have the expansions
\[
\begin{aligned}
 \theta_2(z)&=\sum_{n\in\Z}q_z^{(n+1/2)^2}=2q_z^{1/4}+O(|q_z|^{9/4}),\\
 \theta_4(z)&=\sum_{n\in\Z}(-1)^n q_z^{n^2}=1-2q_z+O(|q_z|^4)
\end{aligned}
\]
as $\ImagPart z\to\infty$.
The coefficient $2$ in $\theta_2$ comes from the two half-integers nearest zero, $\pm1/2$.
In a product of $d$ such factors we need exactly $4m$ factors of $\theta_2$ to get the exponent $m$.
Thus
\[
 \theta_2(z)^{4m}\theta_4(z)^{d-4m}=16^m q_z^m+O(|q_z|^{m+1}).
\]

On the imaginary axis $S(\ii t)=\ii/t$, and Poisson summation gives
\[
 \theta_2(\ii/t)=\sqrt t\,\theta_4(\ii t)
 \quad\text{and}\quad
 \theta_4(\ii/t)=\sqrt t\,\theta_2(\ii t).
\]
Together the $d$ factors supply exactly $t^{d/2}=(\ii t)^{d/2}$.
After cancellation the product has $d-4m$ factors of $\theta_2$ and $4m$ factors of $\theta_4$.
Its leading exponent is $s=(d-4m)/4=2r-m$.
Since the first nonconstant term of $E$ has exponent $m$, its contribution after division tends to zero precisely when $m>s$, or $m>r$.
In our two dimensions $m-s=2$.

At $\ii/t$ the contribution of a term of $B$ with exponent $p>0$ is of order $q_{\ii t}^{p-s}=\ee^{-\pi t(p-s)}$ as $t\to\infty$.
In dimension $8$ we have $s=0$, so every such term tends to zero.
In dimension $24$ we have $s=2$, so terms with $0<p<2$ would grow and a term with $p=2$ would survive.

Every even unimodular lattice has dimension $8r$ for some integer $r$ \cite{Nebe2013}.
Its minimum squared length $m$ satisfies
\[
 m\le 2+2\left\lfloor\frac{r}{3}\right\rfloor
\]
by Corollary 2.14 in the same paper.
For $r\ge6$ the right side is at most $r$, and among the first five integers only $r=1$ and $r=3$ allow $m>r$.
This explains why our choice of denominator singles out dimensions $8$ and $24$.

\section{Theta series}

From now on $r$ is $1$ or $3$, so $s=r-1$, $m=s+2$ and $m+s=2r$.
We choose the scale at which the centers of two touching balls are $\sqrt m$ apart.

Let $\rho$ denote the number of centers per unit volume.
We divide the number of centers in the ball of radius $R$ about the origin by its volume and take the upper limit as $R\to\infty$.
For a periodic packing the limit exists and equals the number of centers in a period divided by its volume.
For $\Lambda$ we have $\rho=1$ since its covolume, the volume of a fundamental cell, is one.
Multiplying the bound $\rho\le1$ by the volume $\pi^{4r}(\sqrt m/2)^d/(4r)!$ of one ball gives the densities in Theorem \ref{thm:packing}.

Cohn and Elkies use just one cube in their reduction to periodic packings (see Appendix A in \cite{CohnElkies2003}).
From any packing we can make a periodic one by repeating the centers in a half-open cube of side $T$, with period $T+\sqrt m$ in each coordinate.
The extra $\sqrt m$ keeps the centers in neighboring copies far enough apart.
The centers now form a finite union of translates of $(T+\sqrt m)\Z^d$.
If $\rho\le1$ for this periodic packing, the original cube contains at most $(T+\sqrt m)^d$ centers.

In a tiling of space by cubes of side $T$, every cube that meets a ball of radius $R$ lies in the concentric ball of radius $R+\sqrt d\,T$.
Thus the number of centers in the ball divided by its volume is at most
\[
 \left(1+\frac{\sqrt m}{T}\right)^d
 \left(1+\frac{\sqrt d\,T}{R}\right)^d.
\]
Letting $R$ and then $T$ tend to infinity gives the desired bound.
For an upper bound on the volume covered inside the ball we count centers out to radius $R+\sqrt m/2$ and multiply by the volume of one packing ball.

For the density bound it thus suffices to consider packings with a cube as a period cell.
For uniqueness we must allow any full rank lattice of periods.

We may assume $\rho\ge1$, since a periodic packing with $\rho<1$ already satisfies the bound and cannot give equality.
If we have packed the balls too well, we can afford to spread them out a little.
We dilate the configuration of centers by the factor $\rho^{1/d}$, keeping the balls the same size.
There is now exactly one center per unit volume.
If $\rho>1$, all distances between distinct centers are now strictly greater than $\sqrt m$.
If $\rho=1$, we have changed nothing.

Let $\Gamma$ be a full rank lattice of periods after dilation and let $x_1,\ldots,x_N$ represent the centers modulo $\Gamma$.
Since there is now one center per unit volume, $\covol(\Gamma)=N$.

The averaged theta series of the dilated packing is
\[
 A(z)=\frac{1}{N}\sum_{i,j=1}^N\sum_{v\in\Gamma}q_z^{|x_i-x_j+v|^2}.
\]
Its transform $B$ under $S$ has frequencies in the dual lattice $\Gamma^*$.
In our normalization the theta function identity of Odlyzko and Sloane \cite{OdlyzkoSloane1980} reads
\begin{equation}\label{eq:poisson}
 B(z)=z^{-4r}A(Sz)
 =\frac{1}{N^2}\sum_{\nu\in\Gamma^*}
 \left|\sum_{i=1}^N\ee^{2\pi\ii \nu\cdot x_i}\right|^2 q_z^{|\nu|^2}.
\end{equation}
The identity follows from Poisson summation on $\Gamma$ applied to the Gaussian $\ee^{-\pi\ii |x|^2/z}$, whose Fourier transform at frequency $\nu$ is $z^{4r}q_z^{|\nu|^2}$ in the convention $\ee^{-2\pi\ii x\cdot\nu}$.
One factor of $1/N$ comes from averaging and the other from the covolume.
Summing the phases over $i$ and $j$ gives the squared modulus in \eqref{eq:poisson}, as in the proof of Theorem 3.1 in \cite{CohnElkies2003}.

For $\nu=0$ the inner sum is $N$, so the constant term of $B$ is one, just as it is for $A$.
We group the terms in $A$ by squared distance $\delta$ and those in $B$ by squared frequency $p=|\nu|^2$.
Calling the corresponding coefficients $\alpha_\delta$ and $\beta_p$, we have
\begin{equation}\label{eq:pair}
 A(z)=1+\sum_{\delta\ge m}\alpha_\delta q_z^\delta
 \quad\text{and}\quad
 B(z)=1+\sum_{p>0}\beta_p q_z^p.
\end{equation}
The exponents need not be integers, but only finitely many lie below any fixed bound.
Both series have nonnegative coefficients and converge absolutely in $\UpperHalf$.
The minimum distance gives us a gap in the exponents of $A$.
The formula for $B$ gives no such gap.\footnote{The gap in $A$, the nonnegative coefficients and the two constant terms correspond to the constraints in Cohn's dual linear program (see Section 4 in \cite{Cohn2002}).}

Each summand of $A$ is positive at $\ii y$ and changes only its argument as we move horizontally to $\xi+\ii y$.
The triangle inequality therefore gives $|A(\xi+\ii y)|\le A(\ii y)$ for real $\xi$ and $y>0$.
For $B$ we need to know exactly how much we lose in the real part when we move one unit.
The term with exponent $p$ picks up a factor $\ee^{\pi\ii p}$, so
\begin{equation}\label{eq:loss}
 B(\ii t)-\RealPart B(1+\ii t)
 =\sum_{p>0}\beta_p(1-\cos\pi p)\ee^{-\pi tp}.
\end{equation}
The factor $1-\cos\pi p=2\sin^2(\pi p/2)$ vanishes to second order at every even integer.
The same squared sine, with $p$ the squared radius, appears in Viazovska's construction \cite{Viazovska2017} and its extension to dimension $24$ \cite{CKMRV2017}.

As Cohn and Elkies explain, equality in their bound forces the auxiliary function to vanish on the nonzero vectors of the lattice and its Fourier transform to vanish on the nonzero vectors of the dual lattice \cite{CohnElkies2003}.
Here $\Lambda$ is its own dual, so the two radial functions must vanish at the same prescribed radii.
Beyond the shortest length, neither function can change sign at any of these zeros.
One might try prescribing more and more double zeros at the successive vector lengths.
The numerical experiments of Cohn and Miller show how this can introduce unwanted sign changes elsewhere (see Section 4 and the discussion of Table 2 in \cite{CohnMiller2016}).

De Laat and Vallentin explain how Viazovska obtained the double zeros by multiplying Laplace transforms by the squared sine \cite{deLaatVallentin2016}.
In their interview Cohn recalls trying the Laplace transform of a modular form years earlier and being unable to get the right zeros without Viazovska's factor.

For us the squared sine in \eqref{eq:loss} comes just from translating by one.
For $E(z)=\sum_{v\in\Lambda}q_z^{|v|^2}$ the same translation costs us nothing since all the squared lengths are even.
In fact $E(z+1)=E(z)$, and Poisson summation gives $E(Sz)=z^{4r}E(z)$ since $\Lambda^*=\Lambda$.
If $C$ is the number of minimal vectors of $\Lambda$, then $E(z)=1+Cq_z^m+O(|q_z|^{m+2})$.
Hence
\begin{equation}\label{eq:top}
 A(z)-E(z)=(\alpha_m-C)q_z^m+o(|q_z|^m)
\end{equation}
as $\ImagPart z\to\infty$, where $\alpha_m=0$ if the term is absent.
The estimate is uniform in $\RealPart z$ by absolute convergence.
If $A$ and its transform $B$ have nonnegative coefficients, the gap in $A$ determines both series.

\begin{proposition}\label{prop:pair}
Suppose two series of the form \eqref{eq:pair} have nonnegative coefficients and real exponents, with only finitely many exponents below each fixed bound.
If they converge absolutely in $\UpperHalf$ and satisfy $A(Sz)=z^{4r}B(z)$, then $A=B=E$.
\end{proposition}

For Theorem \ref{thm:packing} we need only the equality $A=E$.
We can compare coefficients even though the exponents need not be integers.
Indeed, if the coefficients differed, we could divide by the first power at which they differ and let $t\to\infty$ on the imaginary axis.

If $\rho>1$, we have arranged that no two balls touch.
Yet $A=E$ tells us that each ball touches $C>0$ others on average.

If $\rho=1$, every pair of centers in the original packing contributes positively to $A$, so $A=E$ forces all squared distances to be even integers.
Here we follow the argument of Cohn and Elkies (see Lemma 8.2 and the discussion that follows it in \cite{CohnElkies2003}).
With one center at the origin, polarization shows that the inner product of any two centers is an integer.
Thus the group generated by the centers contains $\Gamma$ and lies in $\Gamma^*$, so it is a full rank lattice.
It is even and integral, and the square of its covolume is a positive integer, the determinant of a Gram matrix.
It therefore has at most one point per unit volume.
The centers already account for one point per unit volume, and omitting even one coset of $\Gamma$ would leave too few.
So the centers fill this lattice and its covolume is one.
The even unimodular lattice with minimum squared length $m$ in each of our two dimensions is unique up to isometry \cite{ConwaySloane1999}.

\section{A quotient for both dimensions}

The gap in $A$ ensures that $(A(z)-E(z))/q_z^m$ has a finite limit at infinity.
At zero the hypotheses of Proposition \ref{prop:pair} give us no corresponding gap in $B$.

Along with $\theta_2$ and $\theta_4$ we use the Jacobi theta function
\[
 \theta_3(z)=\sum_{n\in\Z}q_z^{n^2}=1+2q_z+O(|q_z|^4).
\]
Following the notation of \cite{CKMRV2022}, we write $U=\theta_3^4$, $V=\theta_2^4$ and $W=\theta_4^4$.
By Lemma \ref{lem:theta} they never vanish and satisfy the Jacobi identity $U=V+W$.
Translation by one interchanges $U$ and $W$ and negates $V$.
Replacing $z$ by $Sz$ interchanges $V$ and $W$ and multiplies all three by $-z^2$.
The original proofs use these transformation laws and the Jacobi identity both in dimension $8$ \cite{Viazovska2017} and in dimension $24$ \cite{CKMRV2017}.
The expansions at infinity give
\[
\begin{aligned}
 U &=1+8q_z+O(|q_z|^2),\\ V &=16q_z+O(|q_z|^3),\\ 
 W&=1-8q_z+O(|q_z|^2).
 \end{aligned}
\]
Our denominator has $4m$ factors of $\theta_2$ and $4s$ factors of $\theta_4$, so it is $V^mW^s$.
Under $S$ the common factor $(-z^2)^{m+s}=z^{4r}$ cancels, giving the quotient $G$ the two forms
\begin{equation}\label{eq:transform}
 G(z)=\frac{A(z)-E(z)}{V(z)^m W(z)^s}
 \quad\text{and}\quad
 G(Sz)=\frac{B(z)-E(z)}{V(z)^s W(z)^m}.
\end{equation}
By \eqref{eq:top} we have $G(z)\to(\alpha_m-C)/16^m$ as $\ImagPart z\to\infty$.
At the other end of the imaginary axis we have $z=Sw$ with $\ImagPart w\to\infty$.
The constant terms of $B(w)$ and $E(w)$ cancel.
In dimension $8$ we have $s=0$, so $G(Sw)$ tends to zero.
In dimension $24$ we have $s=2$ and $V(w)^2W(w)^4=16^2q_w^2+O(|q_w|^3)$.
Of the nonconstant terms in $B$, only those with $0<p\le s$ can prevent $G(Sw)$ from tending to zero.
Let $\mathcal P$ be the finite collection of these exponents with $\beta_p>0$.

In dimension $8$ this collection is empty, so we can go straight to Section \ref{sec:maximum}, taking only $Y=W/U$ along.

In dimension $24$ each term with $p\in\mathcal P$ needs a correction that stays bounded at infinity.
For $Y=W/U$ the identity $U=V+W$ and the two symmetries give
\[
 Y(Sz)=1-Y(z)\quad\text{and}\quad Y(z+1)=1/Y(z).
\]
Since $Y(Sw)=V(w)/U(w)$, we have
\[
 Y(Sw)=16q_w-128q_w^2+O(|q_w|^3)
 \quad\text{and}\quad
 Y(w)=1-16q_w+O(|q_w|^2)
\]
as $\ImagPart w\to\infty$.
For a nonvanishing analytic function on $\UpperHalf$ that is positive on the imaginary axis, we use the unique analytic logarithm that is real there.
Such a logarithm exists because $\UpperHalf$ is simply connected.
In particular $Y(z)^\sigma=\ee^{\sigma\log Y(z)}$ for real $\sigma$.
In the notation of \cite{CKMRV2022}, we have $Y=1-\lambda$ with $\lambda=V/U$.
For $0<p\le s$ the term $\beta_p q_w^p$ in $B(w)$ contributes $\beta_p \Phi_p(w)/16^p$ to $G(Sw)$, where
\[
 \Phi_p(w)=\frac{(16q_w)^p}{V(w)^s W(w)^m}.
\]
We want to approximate $\Phi_p(w)$ from below on the imaginary axis, with an error tending to zero at infinity.

On the positive imaginary axis let $x=Y(Sw)$.
With $U,V,W$ evaluated at $w$, we have $V=xU$ and $W=(1-x)U$, where $0<x<1$.
Thus
\[
 \Phi_p(w)=\left(\frac{16q_w}{V}\right)^p x^{p-s}(1-x)^{-m}U^{p-2r}.
\]
Both $16q_w/V$ and $UW$ differ from one by $O(|q_w|^2)$ at infinity.
Writing $U^2=UW/(1-x)$ leaves the exponent $-m+r-p/2$ on $1-x$.
Since $m+s=2r$, this exponent is $-(m-s+p)/2$.
Keeping the factors in $x$ gives the approximation $M_p(x)$ defined by
\[
 b=\frac{m-s+p}{2}=1+\frac{p}{2}
 \quad\text{and}\quad
 M_p(x)=x^{p-s}(1-x)^{-b}.
\]
The ratio satisfies
\begin{equation}\label{eq:model}
 \frac{\Phi_p(w)}{M_p(x)}
 =\left(\frac{16q_w}{V}\right)^p(UW)^{p/2-r}
 =\left(\frac{16q_w}{UVW}\right)^p(UW)^{3p/2-r}\ge1.
\end{equation}
Indeed $3p/2\le r$ since $p\le r-1$ and $r\le3$, and Lemma \ref{lem:theta} gives $UVW\le16q_w$ and $UW\le1$.

As $w=\ii t$ tends to zero, $z=Sw=\ii/t$ tends to $\ii\infty$ and $x=Y(z)$ tends to one.
Here $M_p(x)$ blows up, just where we need the correction to stay bounded.
We therefore expand $(1-x)^{-b}$ at zero and keep the terms of $M_p$ with exponent strictly less than $1/2$.
The cutoff comes from the cosine in the real part of $q_w^\sigma$,
\[
 \ee^{-\pi\sigma\ImagPart w}\cos(\pi\sigma\RealPart w).
\]
In the strip $|\RealPart w|<1$ this takes both signs on every horizontal line if $\sigma>1/2$.
For $0\le\sigma<1/2$ the cosine stays positive even on the sides.

Let $\ell$ be the last index we keep, so $-1/2\le p-s+\ell<1/2$.
The Taylor polynomial $Q_p$ and the resulting correction $P_p$ are
\begin{equation}\label{eq:correction}
 Q_p(x)=\sum_{k=0}^{\ell}\binom{k+p/2}{k}x^k
 \quad\text{and}\quad
 P_p(z)=Y(z)^{p-s}Q_p(Y(z)).
\end{equation}
For example, if $s=2$ and $p=1$, we keep $x^{-1}+3/2$.

Subtracting the correction improves the comparison for $A$.
On the $B$ side each term pays for its own correction.

\begin{lemma}\label{lem:correction}
For fixed $0<p\le s$, let $P_p$ be as in \eqref{eq:correction}.
Then
\begin{equation}\label{eq:correction-error}
 \Phi_p(w)-P_p(Sw)=O\bigl(|q_w|^{\min\{p,1/2\}}\bigr)
\end{equation}
as $\ImagPart w\to\infty$, uniformly for $|\RealPart w|\le1$.
For $w=\ii t$ with $t>0$, let $a=Y(w)$ and $x=Y(Sw)=1-a$.
We have
\begin{equation}\label{eq:axis}
 0<P_p(Sw)\le M_p(x)\le \Phi_p(w)
\end{equation}
and the two estimates
\begin{align}
 P_p(w+1)&>a^s P_p(w),\label{eq:correction-blue}\\
 P_p(Sw)-a^{-m}\RealPart P_p(S(w+1))&\le(1-\cos\pi p)\Phi_p(w).\label{eq:correction-red}
\end{align}
\end{lemma}

\begin{proof}
For $x=Y(Sw)$ the logarithms of $x$ and $1-x$ are $\log Y(Sw)$ and $\log Y(w)$, respectively.
For $16q_w/V$, $UW$ and $16q_w/(UVW)$ we likewise use the analytic logarithms real on the imaginary axis.
All three functions are nonvanishing on $\UpperHalf$ and positive on that axis.
The equalities in \eqref{eq:model} therefore hold throughout $\UpperHalf$ by the identity theorem.

As $\ImagPart w\to\infty$, we have $x=16q_w(1+O(|q_w|))$ and $\Phi_p(w)/M_p(x)=1+O(|q_w|^2)$ uniformly for $|\RealPart w|\le1$.
The Taylor remainder after degree $\ell$ is $O(|x|^{\ell+1})$.
Since $|x^{p-s}|=|x|^{p-s}$, we obtain
\[
 \Phi_p(w)-P_p(Sw)
 =O(|q_w|^{p-s+2})+O(|q_w|^{p-s+\ell+1}).
\]
Since $s\le2$ and $p-s+\ell\ge-1/2$, the two exponents are at least $p$ and $1/2$, respectively, giving \eqref{eq:correction-error}.

For the rest of the proof let $w=\ii t$.
All the Taylor coefficients are positive, so $Q_p(x)\le(1-x)^{-b}$ for $0<x<1$.
This gives \eqref{eq:axis} by \eqref{eq:model}.

Since $Y(z+1)=1/Y(z)$, the sum $\log Y(z+1)+\log Y(z)$ is continuous and takes values in $2\pi\ii\Z$.
Its limit at infinity is zero, so $\log Y(z+1)=-\log Y(z)$.
In particular $P_p(w+1)$ is real.
Let $c_k$ be the coefficient of $x^k$ in $Q_p$.
These coefficients increase strictly since $c_{k+1}/c_k=1+p/(2(k+1))$.
Pairing the terms at indices $k$ and $\ell-k$ gives
\[
 a^\ell Q_p(1/a)-Q_p(a)
 =\sum_{0\le k<\ell/2}(c_{\ell-k}-c_k)(a^k-a^{\ell-k})\ge0.
\]
The inequality is strict when $\ell>0$.
It follows that
\[
 \frac{P_p(w+1)}{P_p(w)}
 =a^{2s-2p}\frac{Q_p(1/a)}{Q_p(a)}
 \ge a^{2s-2p-\ell}\ge a^s.
\]
Indeed $2p+\ell>s$ for $p>1/2$ by the choice of $\ell$, and for $0<p<1/2$ we have $\ell=s$.
At $p=1/2$ the last inequality is an equality, but then $\ell=1$ and the preceding inequality is strict.

In \eqref{eq:correction-red} the power of $Y$ is evaluated at $S(w+1)$, where $Y(S(w+1))=1-1/a=-x/a$.
Since $Y(Sz)=16q_z(1+O(|q_z|))$ and $\log Y(Sz)$ is real on the imaginary axis, we have $\log Y(Sz)=\log16+\pi\ii z+O(|q_z|)$ as $\ImagPart z\to\infty$.
On the line $z=1+\ii t$ the imaginary part therefore tends to $\pi$ as $t\to\infty$.
It can only be an odd multiple of $\pi$, so by continuity it stays equal to $\pi$ all the way down the line.
Thus $\log Y(S(w+1))=\log(x/a)+\pi\ii$.

By construction $Q_p$ is the Taylor polynomial of $(1-v)^{-b}$ at zero through degree $\ell$.
All derivatives of this function are positive for $v<1$.
At $v=-x/a$ the function has value $a^b$, so Taylor's theorem gives
\[
 (-1)^\ell\bigl(Q_p(-x/a)-a^b\bigr)\ge0.
\]
Since $s$ is even and $-1/2\le p-s+\ell<1/2$, we have $(-1)^\ell\cos\pi p\ge0$.
Taking real parts and using $m-s+p=2b$ gives
\[
 a^{-m}\RealPart P_p(S(w+1))
 =(\cos\pi p)\,x^{p-s}a^{-2b}Q_p(-x/a)
 \ge(\cos\pi p)\,M_p(x).
\]
We now subtract this lower bound from the upper bound $M_p(x)$ for $P_p(Sw)$ in \eqref{eq:axis}.
The difference is at most $(1-\cos\pi p)M_p(x)$, which is at most $(1-\cos\pi p)\Phi_p(w)$.
\end{proof}

\section{The maximum principle}\label{sec:maximum}

Subtracting each correction with the coefficient of the corresponding term gives a function $F$ with real part $u$,
\begin{equation}\label{eq:F}
 F(z)=G(z)-\sum_{p\in\mathcal P}\frac{\beta_p}{16^p}P_p(z)
 \quad\text{and}\quad u(z)=\RealPart F(z).
\end{equation}
The function $F$ is analytic in $\UpperHalf$ and real on the positive imaginary axis.
An interior maximum of $u$ would force $F$ to be constant.

The lines $\RealPart z=\pm1$ and their images under $S$ bound the region
\[
 \Omega=\{z\in\UpperHalf:|\RealPart z|<1\quad\text{and}\quad|\RealPart(Sz)|<1\}.
\]
The region $\Omega$ is connected and invariant under $S$.
Figure 4.1 in \cite{CKMRV2022} shows the same region, denoted there by $D$.
Whenever $u$ is positive at the tail of either arrow in the picture, it is at least as large at the tip.

\par
\begingroup
\centering
\begin{tikzpicture}[x=2.9cm,y=2.9cm,>=stealth,black]
 \coordinate (A) at (1,1.2);
 \coordinate (B) at (0,1.2);
 \coordinate (C) at ({-25/61},{30/61});
 \coordinate (D) at (0,{5/6});

 \draw[thin] (-1.22,0)--(1.22,0);
 \draw[thin,dashed] (0,0)--(0,1.43);
 \draw[thick] (-1,1.5)--(-1,0)
  arc[start angle=180,end angle=0,radius=.5]
  arc[start angle=180,end angle=0,radius=.5]
  --(1,1.5);

 \foreach \x in {-1,0,1}
  \fill (\x,0) circle (1.5pt) node[below] {$\x$};

 \node at (0,1.52) {$\infty$};
 \node at (-.55,1.05) {$\Omega$};

 \draw[->,thick,blue,shorten <=2pt,shorten >=2pt]
  (A)--(B);
 \draw[->,thick,red,shorten <=2pt,shorten >=2pt]
  (C) to[bend left=15] (D);

 \fill (A) circle (1.4pt) node[right] {\small $1+\ii t$};
 \fill (B) circle (1.4pt) node[above right] {\small $\ii t$};
 \fill (C) circle (1.4pt);
 \fill (D) circle (1.4pt) node[right] {\small $\ii/t$};
 \node at (-.5,.22) {\small $S(1+\ii t)$};
\end{tikzpicture}\\
{\small Applying $S$ to the endpoints of the blue arrow gives the endpoints of the red arrow.}
\par
\endgroup

\begin{lemma}\label{lem:arrows}
Let $w=\ii t$ with $t>0$ and write $a=Y(w)$, so $0<a<1$.
For the function $u$ in \eqref{eq:F} we have
\begin{equation}\label{eq:arrows}
 u(w+1)\le a^s u(w)
 \quad\text{and}\quad
 u(S(w+1))\le a^m u(Sw).
\end{equation}
The first inequality is strict if $\mathcal P$ is nonempty.
\end{lemma}

\begin{proof}
For the blue arrow we use $\RealPart A(w+1)\le A(w)$, which follows from the nonnegativity of the coefficients of $A$.
Translation leaves $E$ and $V^m$ unchanged and replaces $W$ by $U=W/a$.
Thus $\RealPart G(w+1)\le a^s G(w)$.
By \eqref{eq:correction-blue} in Lemma \ref{lem:correction}, each $P_p$ satisfies the strict reverse inequality.
Subtracting the corrections gives the first inequality in \eqref{eq:arrows}, with strict inequality if there is even one correction.

For the red arrow we use $W(w+1)=W(w)/a$ and the evenness of $s$ in \eqref{eq:transform} to obtain
\[
 G(Sw)-a^{-m}\RealPart G(S(w+1))
 =\frac{B(w)-\RealPart B(w+1)}{V(w)^s W(w)^m}.
\]
By \eqref{eq:loss} the contribution of $p\in\mathcal P$ to the right side is $\beta_p(1-\cos\pi p)\Phi_p(w)/16^p$.
By \eqref{eq:correction-red} this covers what we subtract on the left for that same $p$.
All the other terms on the right are nonnegative, so $u(Sw)-a^{-m}u(S(w+1))\ge0$.
\end{proof}

Since $F$ is real on the positive imaginary axis, the analytic functions $F(z)$ and $\overline{F(-\overline z)}$ agree there.
By the identity theorem they agree throughout $\UpperHalf$, so reflection in the imaginary axis gives the comparisons on the other two sides.

The arrows cover the boundary except at the four ends of $\Omega$, namely $-1$, $0$, $1$ and $\infty$.
We approach each end through $\Omega$ or along its sides.

As $z=Sw$ tends to zero, we have $|\RealPart w|\le1$ and $|w|\to\infty$, so $\ImagPart w\to\infty$.
Pairing each correction in \eqref{eq:F} with the corresponding term of $B$ gives
\begin{equation}\label{eq:zero}
 F(Sw)=\sum_{p\in\mathcal P}\frac{\beta_p}{16^p}\bigl(\Phi_p(w)-P_p(Sw)\bigr)
 +\frac{\sum_{p>s}\beta_p q_w^p-(E(w)-1)}{V(w)^s W(w)^m}.
\end{equation}
The last fraction tends to zero since all the exponents in the numerator exceed $s$ and only finitely many lie below any fixed bound.
Each difference in the finite sum tends to zero by \eqref{eq:correction-error} in Lemma \ref{lem:correction}.
Hence $F(Sw)\to0$.

On the imaginary axis each difference in \eqref{eq:zero} is nonnegative by \eqref{eq:axis}, and the tail of $B$ is nonnegative too.
The only negative contribution comes from $1-E(w)$, which after division by $V(w)^sW(w)^m$ is $O(|q_w|^{m-s})=O(|q_w|^2)$.

At infinity $G$ has a finite real limit by \eqref{eq:top} and each $P_p$ tends to $Q_p(1)$ since $Y\to1$.
Let $L$ be the limit of $F$ at infinity.
On the axis, replacing $A(w)$ by $1+\alpha_m q_w^m$ can only lower $F(w)$ and leaves $L$ unchanged.
What remains has an ordinary convergent power series in $q_w$ near zero, since the numerator of $G$ still vanishes to order at least $m$.
Together with the estimate at zero, this gives
\begin{equation}\label{eq:axis-bounds}
 u(\ii/t)\ge -K\ee^{-2\pi t}
 \quad\text{and}\quad
 u(\ii t)\ge L-K\ee^{-\pi t}
\end{equation}
for some $K>0$ and all sufficiently large $t$.

At the other two ends $\pm1$ we have $\limsup u\le0$.
By symmetry it suffices to consider $z\to1$.
The change of variables $z=1+Sw$ sends $z=1$ to $w=\infty$.
Then $Sz=-1-1/(w-1)$.
The conditions $\RealPart z\le1$ and $\RealPart(Sz)\ge-1$ give $0\le\RealPart w\le1$.
Thus $\ImagPart w\to\infty$ and, writing $y=\ImagPart z$, we have $y|w|=\ImagPart w/|w|\to1$.

The transformation laws give
\[
 G(z)=\frac{w^{-4r}A(z)-E(w)}{W(w)^m U(w)^s}.
\]
The triangle inequality and \eqref{eq:poisson} give
\[
 |w^{-4r}A(z)|\le\frac{A(\ii y)}{|w|^{4r}}
 =\frac{B(\ii/y)}{(y|w|)^{4r}}\to1.
\]
Since $E(w)$, $W(w)$ and $U(w)$ all tend to one, we get $\limsup\RealPart G\le0$.

Each $P_p$ is a sum of powers $Y^\sigma$ with positive coefficients and $\sigma<1/2$.
Since $\log Y(1+Sw)=-\log Y(Sw)$, we have
\[
 Y(z)^\sigma=(16q_w)^{-\sigma}(1+O(|q_w|)).
\]
Negative powers tend to zero.
For $0\le\sigma<1/2$ the real part of the leading term is positive since $|\pi\sigma\RealPart w|\le\pi\sigma<\pi/2$.
The error tends to zero, so subtracting the corrections gives $\limsup u\le0$.

Suppose $F$ is nonconstant and let $M=\max\{0,L\}$.
If $u$ exceeded $M$ at some point, we could cut off neighborhoods of all four ends on which $u$ is smaller than at that point.
The remaining region, including its sides, is compact, so $u$ would attain a positive global maximum there.
By Lemma \ref{lem:arrows} any nonnegative global maximum on a side is also attained on the imaginary axis, since both multipliers in \eqref{eq:arrows} lie in $(0,1]$.
The maximum principle therefore gives $u<M$ throughout $\Omega$ and on its sides, since equality too would give a nonnegative maximum.

For $w=\xi+\ii t$ with $|\xi|\le1$ and $t\ge1$ we have $|\RealPart(Sw)|\le1/2$, so both $w$ and $Sw$ lie in $\Omega$ or on its sides.
On this half-strip let $v(w)=M-u(w)$ if $L\ge0$ and $v(w)=M-u(Sw)$ otherwise.
In either case $v$ is positive and harmonic, with limit zero at infinity.
At the cutoff exponent $1/2$ the harmonic function
\[
 \RealPart q_w^{1/2}=\ee^{-\pi t/2}\cos\frac{\pi\xi}{2}
\]
vanishes on both vertical sides.
Since $v$ has a positive minimum on the base $t=1$, we have $v(w)\ge\varepsilon\RealPart q_w^{1/2}$ there for some $\varepsilon>0$.
The minimum principle extends the inequality to the whole half-strip, since both functions tend uniformly to zero at infinity.
On the imaginary axis this inequality and \eqref{eq:axis-bounds} give
\[
 \varepsilon\ee^{-\pi t/2}\le v(\ii t)\le K\ee^{-\pi t},
\]
which is impossible for large $t$.

Thus $F$ is constant, and its limit at zero gives $F=0$.
If there were even one correction, the blue arrow would now give $0<0$.
Thus $\mathcal P$ is empty and $G=0$.
It follows that $A=E$ and $B(z)=z^{-4r}E(Sz)=E(z)$.
This proves Proposition \ref{prop:pair} and hence Theorem \ref{thm:packing}.

\section{The theta identities}

\begin{lemma}\label{lem:theta}
The functions $U,V,W$ are nonvanishing on $\UpperHalf$ and satisfy $U=V+W$ and the transformation laws used in \eqref{eq:transform}.
On the positive imaginary axis they are positive and satisfy
\[
 UW\le1\quad\text{and}\quad UVW\le16q_z.
\]
\end{lemma}

\begin{proof}
The translation laws follow by replacing $z$ by $z+1$ in the three series.
For the transformation under $S$ we apply Poisson summation to the one-dimensional Gaussian, first with a shift of $1/2$ and then with no shift.
Taking fourth powers gives
\[
 V(Sz)=-z^2W(z)\quad\text{and}\quad U(Sz)=-z^2U(z).
\]
Since $S^2z=z$, we also have $W(Sz)=-z^2V(z)$.

For the Jacobi identity we square each theta series and replace the two summation indices by half their sum and half their difference.
If the original indices are integers, the new ones are either both integers or both half-integers.
These two cases enter with opposite signs in $\theta_4^2$.
If the original indices are half-integers, exactly one new index is an integer.
Thus
\[
\begin{aligned}
 \theta_3(z)^2&=\theta_3(2z)^2+\theta_2(2z)^2,\\
 \theta_4(z)^2&=\theta_3(2z)^2-\theta_2(2z)^2,\\
 \theta_2(z)^2&=2\theta_2(2z)\theta_3(2z).
\end{aligned}
\]
Squaring the first two identities and subtracting gives $U-W=V$.
Multiplying them together gives $\theta_3(z)^2\theta_4(z)^2=W(2z)$, hence $UW=\theta_4(2z)^8$.
If either $\theta_3$ or $\theta_4$ vanished at $z$, then $\theta_4$ would vanish at $2z$, hence at $4z$, and so on.
This is impossible since $\theta_4(2^n z)\to1$.
For $\theta_2$ the last duplication identity gives the same argument since $\theta_2(z)/(2q_z^{1/4})=1+O(|q_z|^2)$ at infinity.

On the imaginary axis $\theta_4$ is positive by continuity.
The alternating series estimate gives $\theta_4\le1$, so $UW\le1$.
For the other inequality we divide the product of the three theta functions by its first term.
The resulting quotient is $\Psi(z)=\theta_2(z)\theta_3(z)\theta_4(z)/(2q_z^{1/4})$.
The duplication identities give $\Psi(z)^2=\Psi(2z)\theta_4(2z)^3\le \Psi(2z)$.
Iteration gives $\Psi(z)^{2^n}\le \Psi(2^n z)\to1$.
Hence $\Psi(z)\le1$, and taking fourth powers proves $UVW\le16q_z$.
\end{proof}

\section*{A little beach fun in dimension 2}

We can leave the theta series at home and take just the map $Sz=-1/z$ and the maximum principle to the beach.

Consider a packing of unit disks in the plane.
Following Hales, intersect each Voronoi cell with the disk of radius $2/\sqrt3$ about its center \cite{Hales2012}.
Show that what remains has area at least $2\sqrt3$, with equality only for a regular hexagon.
This gives the classical theorem of circle packing.

\noindent
\emph{Hint.} No three centers can lie in an open disk of radius $2/\sqrt3$.
Consider the sector
\[
 0<\arg z<\frac{\pi}{3}.
\]
How large can $c$ be if we want
\[
 \frac{\ImagPart z+\ImagPart(Sz)}{2}\ge c\arg z
\]
throughout this sector?
The rest is for the reader to enjoy.

\medskip

Chicago, December 31, 2026.
\end{document}